\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Exponential gaps in Gaussian optimization]{Exponential gap laws for Gaussian optimization over binary polytopes and matroid bases}
\subjclass[2020]{Primary 60G15, 60E15; Secondary 05B35, 90C27}
\keywords{Gaussian process, argmax, anti-concentration, isolation lemma, second best solution, matroid optimization, order statistics}
\hypersetup{pdftitle={Exponential gap laws for Gaussian optimization over binary polytopes and matroid bases},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
For a finite Gaussian process we minimize, over all deterministic means, the probability that the winner beats every rival by more than a prescribed multiple of the variance of their difference. Equal means attain the minimum simultaneously at all thresholds. The answer is a common overlap integral, monotone under expansion of the canonical metric. Gaussian width and circumradius give a uniform exponential limit. For any matroid with independent unit-variance Gaussian weights the normalized margin equals the ordinary gap between the two best bases. This gives a least favorable law for the second-best spanning tree and for every adjacent order spacing under arbitrary deterministic shifts. For binary polytopes the largest edge Hamming length controls convergence in total variation. In particular, for every matroid with $N$ bases the centered ordinary gap times the Gaussian width has total variation error $O(1/\sqrt{\log N})$ from a mean-one exponential. This order is sharp even for simple graphs.
\end{abstract}
\maketitle

\section{A least favorable Gaussian experiment}

Let $G$ be standard Gaussian in $\R^d$, $a_1,\ldots,a_N$ distinct vectors, $N\ge2$, and $b_i$ arbitrary real numbers. Set
\[
 X_i=\langle a_i,G\rangle,\quad S_i=X_i+b_i,\quad
 I=\arg\max_i S_i,\quad
 M_b=\min_{j\ne I}\frac{2(S_I-S_j)}{\|a_I-a_j\|^2}.
\]
The maximizer is almost surely unique. The denominator is the canonical squared distance $\Var(X_I-X_j)$ with the index in the variance held fixed. Thus the definition only needs the joint law of the scores. Put
\[
 w=\E\max_i X_i,\qquad R=\min_c\max_i\|a_i-c\|.
\]

\begin{theorem}\label{overlap}
For every $t\ge0$, writing $\phi_d$ for the standard Gaussian density,
\begin{align}
 \inf_b\PP(M_b>t)&=\PP(M_0>t)=H(t),\label{min}\\
 H(t)&=\int_{\R^d}\min_i\phi_d(y+t a_i)\,dy,\label{identity}\\
 e^{-tw-t^2R^2/2}&\le H(t)\le e^{-tw}.\label{bounds}
\end{align}
The function $H$ is log-concave. A vector $b$ attains the infimum for every $t$ precisely when all vertices of $\operatorname{conv}\{a_i\}$ have one common bias and every other bias is at most that value.
\end{theorem}

Chernozhukov, Chetverikov and Kato \cite{CCK} study concentration of the maximum itself. Belloni, Fang and Shen \cite{BFS} compare maxima over specified index sets. Here the two sides of a comparison depend on the observed winner. The same worst-case means work for every threshold, even for singular covariance matrices. In Section~\ref{sec:bases} the variance normalization disappears in an important class of discrete optimization problems.

\begin{proof}
In the event $I=i$, $M_b>t$, write $G=y+t a_i$. Its inequalities become
\[
 \langle a_i,y\rangle+b_i+\tfrac t2\|a_i\|^2
 >
 \langle a_j,y\rangle+b_j+\tfrac t2\|a_j\|^2\quad(j\ne i).
\]
These transformed cells partition $\R^d$ up to null boundaries. In cell $i$ the probability integrates $\phi_d(y+t a_i)$. With $b=0$ the selected density is the smallest one at each $y$ for $t>0$. This proves \eqref{min} and \eqref{identity}, including $t=0$ by continuity.

For positive $t$, maximizing the unbiased expression above selects only vertices by strict convexity in $a_i$. This proves sufficiency of the bias condition. Conversely, equality for each $t>0$ forces the two selectors to agree almost everywhere. The maxima of the two families of affine functions then have identical gradients almost everywhere and differ by a constant. Indeed their difference is continuous piecewise affine and constant on each full-dimensional cell. Every vertex wins on some open set by taking a sufficiently large exposing vector. Its bias must equal this constant. Evaluating at $y=0$ and sending $t$ to zero bounds every remaining bias by it.

The integrand in \eqref{identity} is jointly log-concave in $(y,t)$ by taking the minimum of the concave logarithms. Pr\'ekopa's theorem \cite{P} applies. In the equivalent expression
\[
 H(t)=\E\exp\left(-t\max_i\{\langle a_i,G\rangle+
                   t\|a_i\|^2/2\}\right)
\]
the right derivative at zero is $-w$ by Gaussian integrability. The tangent to $\log H$ gives the upper bound. Translating the $a_i$ by their circumcenter changes neither $w$ nor the integral. Jensen's inequality now gives the lower bound.
\end{proof}

\begin{corollary}\label{expo}
For $u\ge0$ one has
\[
 0\le e^{-u}-\PP(wM_0>u)\le
 \frac{R^2}{2w^2}u^2 e^{-u}.
\]
In particular, for any sequence with $R/w\to0$ the rescaled margin tends to a mean-one exponential in distribution and in every positive moment. For every $b$ and $u$, $\PP(wM_b>u)$ is at least the corresponding central survival probability.
\end{corollary}
\begin{proof}
Apply \eqref{bounds} and $1-e^{-x}\le x$, then integrate the exponential bound.
\end{proof}

\section{A comparison of Gaussian metrics}

\begin{theorem}\label{comparison}
For another centered Gaussian family $Y$ on the same finite index set write $H_Y$ for \eqref{identity} in any Gaussian representation. If
$\E(Y_i-Y_j)^2\ge\E(X_i-X_j)^2$ for every pair, then
$H_Y(t)\le H_X(t)$ at every $t\ge0$.
\end{theorem}
\begin{proof}
Let $X,Y$ be independent, let $C_s$ be the covariance of
$U_s=\sqrt{1-s}\,X+\sqrt{s}\,Y$ and write $D=C_1-C_0$.
Set $L_i=tU_{s,i}-t^2(C_s)_{ii}/2$ and, for $p>0$, put
\[
 F(x)=\left(\sum_i e^{-p x_i}\right)^{-1/p}.
\]
This increases to $\min_i e^{x_i}$. The identity
$F(x+r\mathbf 1)=e^r F(x)$ gives $\sum_j F_{ij}=F_i$ for its partial derivatives. For $i\ne j$,
$F_{ij}=(p+1)F e^{-p(x_i+x_j)}/(\sum_k e^{-p x_k})^2$ is positive.
Differentiation followed by ordinary Gaussian integration by parts gives
\[
 \frac{d}{ds}\E F(L)
 =-\frac{t^2}2\sum_{i<j}(D_{ii}+D_{jj}-2D_{ij})\E F_{ij}(L)\le0.
\]
Indeed the covariance term is $(t^2/2)\sum D_{ij}\E F_{ij}$ and the drift subtracts $(t^2/2)\sum D_{ii}\E F_i$. The derivatives for fixed $p$ have at most exponential growth. The representation through $X,Y$ works also at singular covariances by continuity at the endpoints. Pass to the limit in $p$ and use the symmetry of the Gaussian in \eqref{identity}.
\end{proof}

\begin{corollary}\label{ordinary}
If $m\le\|a_i-a_j\|\le L$ for all distinct pairs, $m>0$, then for the ordinary winner gap $\Delta_b=S_I-\max_{j\ne I}S_j$,
\[
 \PP(\Delta_b>r)\ge H_X(2r/m^2)\ge
 N\int_{\R}\phi_1(z)\Phi(z-\sqrt{2}Lr/m^2)^{N-1}\,dz ,
\]
where $\Phi$ is the standard normal distribution function. Both bounds are equalities for centered independent scores of variance $m^2/2$ with $L=m$.
\end{corollary}
\begin{proof}
One has $\Delta_b\ge m^2M_b/2$. Compare with independent scores of variance $L^2/2$ and condition on the value of the winning coordinate.
\end{proof}

\section{Second-best bases and spanning trees}\label{sec:bases}

Let a matroid on $n$ elements have rank $k$ and at least two bases. Give the elements independent $N(\theta_i,1)$ weights, with arbitrary fixed $\theta$. Let $W$ be the maximum total basis weight for centered inputs and put $w=\E W$. Let $\Delta_\theta$ be the difference between the highest and second-highest total weights for the shifted inputs.

\begin{theorem}\label{bases}
For every such matroid and $t\ge0$,
\[
 \inf_\theta \PP(\Delta_\theta>t)=
 \PP(\Delta_0>t)=e^{-kt^2/2}\E e^{-tW}.
\]
Moreover the bounds in Corollary~\ref{expo} hold for $\Delta_0$ with $R^2$ replaced by $k(1-k/n)$.
\end{theorem}
\begin{proof}
Use incidence vectors of bases as the $a_i$. For the best basis $B$ and any other basis $C$, pair $C\setminus B$ bijectively with $B\setminus C$ so that replacing the matched element in $B$ by its partner preserves a basis. To see Hall's condition, for $A\subseteq C\setminus B$ let $N(A)$ be its possible partners. Each element of $A$ is spanned by $(B\cap C)\cup N(A)$, by its fundamental circuit in $B$. Independence of $(B\cap C)\cup A$ gives $|N(A)|\ge |A|$.

The total loss to $C$ is therefore the sum of $|C\setminus B|$ single-exchange losses. The smallest such loss is the ordinary gap and also the smallest average loss. Since the squared distance of the incidence vectors is $2|C\setminus B|$, the latter minimum is precisely $M_b$. All squared norms are $k$, giving the formula. Centering at the constant vector $k/n$ gives the radius bound.
\end{proof}

For a connected graph this computes the worst-case instability of the maximum spanning tree under independent Gaussian edge weights. A perturbation of at most $\epsilon$ per edge cannot change the best tree if the smallest exchange loss exceeds $2\epsilon$. If that loss is less, perturbing just the two exchanged edges suffices. Thus the sharp worst-case probability over the means can be evaluated from the distribution of a single maximum tree weight.

The overlap formula also gives a bounded simulation using one maximum basis per sample and threshold. Fix a basis with incidence vector $c$, and let $W(x)$ be the maximum basis weight for input $x$. Translate all vectors by $-c$ in \eqref{identity}. Since $\|a_i-c\|^2/2=k-\langle a_i,c\rangle$, the integrand relative to the Gaussian law becomes
\[
 \exp\{-t[W(G-tc)-\langle G-tc,c\rangle]\}.
\]
It lies in $[0,1]$ because the anchor basis is feasible. Averaging $m$ independent draws gives simultaneous error at most $\sqrt{\log(2l/\alpha)/(2m)}$ at $l$ fixed thresholds with probability at least $1-\alpha$, by Hoeffding's inequality and a union bound. The companion uses Kruskal's algorithm on graphs.

For the uniform matroid the gap is the spacing between ranks $k$ and $k+1$ in decreasing order. The exponential limit holds along \emph{every} sequence $1\le k<n$ as $n\to\infty$. By symmetry take $k\le n/2$. Choosing the better member in each of $k$ disjoint pairs gives $w\ge k/\sqrt\pi$, sufficient as $k\to\infty$. For bounded $k$, take the best member of each of $k$ groups of $\lfloor n/k\rfloor$ elements. The expected group maximum diverges by monotone convergence after subtracting the first member.

\section{Beyond normal inputs}

\begin{proposition}\label{convex}
Let $G$ have density $p=e^{-V}$ on $\R^d$ with $V$ differentiable and strictly convex. Use scores $S_i=\langle a_i,\nabla V(G)\rangle+b_i$ and $v_{ij}=a_i-a_j$. Write
$D_V(y,x)=V(y)-V(x)-\langle\nabla V(x),y-x\rangle$.
For $t>0$ the minimum over $b$ of the probability that
\[
 S_I-S_j>t^{-1}D_V(G-tv_{Ij},G)\quad\text{for all }j\ne I
\]
equals $\int\min_i p(y+t a_i)\,dy$, attained at zero biases.
\end{proposition}
\begin{proof}
With $G=y+t a_i$ the inequalities say that $V(y+t a_i)+tb_i$ is largest. The original and transformed ties are null by strict increase of directional derivatives and of finite differences in the pair direction. Integrating the selected density gives the claim as in Theorem~\ref{overlap}.
\end{proof}

\begin{corollary}\label{score}
Assume in addition that $V$ is twice continuously differentiable with $0\preceq\nabla^2 V\preceq LI$. Put
\[
 w_V=\E\max_i\langle a_i,\nabla V(G)\rangle .
\]
Let $T_b$ be the supremum of the positive thresholds passing the test in Proposition~\ref{convex}, allowing infinity. Then
\[
 e^{-tw_V-Lt^2R^2/2}\le
 \inf_b\PP(T_b>t)=\PP(T_0>t)\le e^{-tw_V}.
\]
In particular $w_V T_0$ converges in law to a mean-one exponential whenever $LR^2/w_V^2\to0$.
\end{corollary}
\begin{proof}
For fixed $x$ and nonzero $v$, strict convexity makes $D_V(x-tv,x)/t$ strictly increasing and continuous on the positive half-line, tending to zero at the origin. Thus the test is precisely $T_b>t$. The overlap integral is log-concave by Pr\'ekopa's theorem. Its right derivative at zero equals $-w_V$, since the minimum density has derivative $-p(y)\max_i\langle a_i,\nabla V(y)\rangle$. To justify integration, translate the vectors to include zero in their convex hull and use
\[
 0\le \max_i(V(y+t a_i)-V(y))\le
 t\max_i\langle a_i,\nabla V(y)\rangle +Lt^2 R^2/2
\]
when the circumcenter is zero. The gradient grows at most linearly. Integrable positive log-concave densities have exponential tails here directly, since a sublevel set of $V$ with nonempty interior and finite volume is bounded, and convexity then gives linear growth along every ray from an interior point. Integration of $\nabla p$ gives $\E\nabla V(G)=0$, so the translation preserves $w_V$. The upper estimate follows from the tangent at zero. Applying Jensen to the exponential of the negative maximum gives the lower estimate and hence the limit.
\end{proof}

For an example, let the coordinates of $G$ be independent with density $1/(4\cosh^2(x/2))$. The scores $\tanh(G_j/2)$ are uniform on $(-1,1)$, and $L=1/2$. For the maximum of a sum of $k$ selected scores among $n$ coordinates,
$w_V=k(n-k)/(n+1)$ by the uniform order statistic formula, and $R^2\le k(1-k/n)$. The nonlinear margin therefore has the exponential limit whenever $\min(k,n-k)\to\infty$.

\subsection*{Numerical evaluation}
For explicit rows the companion estimates \eqref{identity} by averaging the translated density ratio. Center the rows by their arithmetic mean. The maximum in the exponential representation is then nonnegative, so each summand lies in $[0,1]$. At $m$ prescribed thresholds a sample of size $N_0$ gives simultaneous additive error at most $\sqrt{\log(2m/\alpha)/(2N_0)}$ with probability at least $1-\alpha$, by Hoeffding's inequality and the union bound. The same samples may be reused across the thresholds.

\section{A dimension-free exponential limit for binary optimization}

Let $\mathcal A\subset\{0,1\}^n$ have $N\ge2$ members. They are all vertices of their convex hull. Let $d$ be the largest Hamming length of an edge of this polytope and use $a_i\in\mathcal A$ in Theorem~\ref{overlap}. The winner gap in binary optimization is a central object in smoothed analysis \cite{BV}. For independent standard Gaussian weights, a single coordinate can change the optimizer only across a polytope edge. This locality controls the entire distribution. Write $d_{\rm TV}$ for the supremum discrepancy over events.

\begin{theorem}\label{binary-TV}
For the centered process,
\[
 d_{\rm TV}\big(\mathcal L(wM_0),\operatorname{Exp}(1)\big)
 \le \min\left\{\frac{R^2}{w^2},\,
           \frac{2d}w+\frac {3d}{4w^2}\right\}.
\]
The second bound holds with $2$ replaced by $\sqrt{\pi/2}$. Moreover $w\ge c\sqrt{\log N}$ for an absolute $c>0$. If all edges have Hamming length $d$, then $M_b=2\Delta_b/d$ almost surely for every bias of the form $b_i=\langle a_i,z\rangle$.
\end{theorem}

\begin{proof}
Write $L(u)=H(u/w)$. Its logarithm is concave with right derivative $-1$ at zero, so $L\le e^{-u}$ and $-L'\ge L$ almost everywhere. It is locally absolutely continuous, including at zero by the finite right derivative. The exponential approximation error is therefore
\[
 \int_0^\infty(e^{-u}+L'(u))_+\,du
 \le\int_0^\infty(e^{-u}-L(u))\,du .
\]
Corollary~\ref{expo} proves the first bound.

Write $x=x(G+b)$ for the maximizing vertex under coordinate shift $b$, and $p_i(b)=\E x_i$. Let $J_{ij}(b)=\partial_{b_j}p_i(b)=\E[G_j x_i]$, by Gaussian convolution. For fixed other coordinates with probability one, varying coordinate $j$ either leaves $x$ fixed or switches it at a single threshold from $x^-$ to $x^+$ with $x_j^-=0$, $x_j^+=1$. Indeed, within each slice the maximizer is unique almost surely. At the threshold the exposed face has just these two vertices, hence is an edge. Thus $\|x^+-x^-\|_1\le d$. Integrating $G_j$ over each side of the threshold yields
\[
 \sum_i |J_{ij}(b)|\le dJ_{jj}(b),\qquad
 \sum_j J_{jj}(b)=\E\langle G,x\rangle\le w .
\]
If the conditional switch probability of the upper slice is $q=1-\Phi(z)$, its conditional coordinate variance is $q(1-q)\le\sqrt{\pi/2}\,\phi_1(z)$ by integrating the Gaussian tail beyond $|z|$. The conditional sum of all component variances is at most $d q(1-q)$. The Efron--Stein inequality applied to each component gives
\[
 \sum_i p_i(0)(1-p_i(0))\le\sqrt{\pi/2}\, d w.
\]

Now translate the vectors by $c=p(0)$ in the overlap formula. Put
$W_t=\max_{a\in\mathcal A}\{\langle G,a-c\rangle+t\|a-c\|^2/2\}$.
Since the coordinates are binary the maximizing vertex has shift $b=t(\mathbf1/2-c)$. The derivative bound on $J$ gives
$\|p(b)-c\|_1\le tdw/2$. Consequently
\[
 2\frac{d}{dt}\E W_t
 =\sum_i[c_i^2+(1-2c_i)p_i(b)]
 \le \sqrt{\pi/2}\,dw+tdw/2 .
\]
Differentiation is allowed by bounded slopes and almost sure uniqueness. Integrate, use $H(t)=\E e^{-t W_t}\ge e^{-t\E W_t}$ and substitute $t=u/w$. The preceding integral for total variation is bounded by
\[
 \int_0^\infty e^{-u}\left(
 \frac{\sqrt{\pi/2}\,d\,u^2}{2w}+\frac{d\,u^3}{8w^2}\right)\,du
 =\frac{\sqrt{\pi/2}\,d}{w}+\frac{3d}{4w^2}.
\]

Differentiating Theorem~\ref{comparison} at zero compares $w$ from below with the expected maximum of $N$ independent $N(0,1/2)$ variables, since squared distances here are at least one. This expectation is at least $c\sqrt{\log N}$ by integrating the normal density in a unit interval above $\sqrt{\log N}/2$ to bound a single upper tail from below, and bounding the expected negative part by that for one variable. Decrease $c$ for the finitely many small $N$.

Finally, at a winning vertex $a$, every displacement $a'-a$ is a nonnegative combination of edge displacements at $a$. This follows by slicing the tangent cone by a hyperplane strictly separating $a$ from all other vertices, sufficiently near $a$. All the displacements lie in one orthant. Their squared Euclidean lengths are their $\ell^1$ lengths, so the normalized loss is an average of incident normalized losses. Also a second-best vertex is adjacent to the winner since it has an improving edge. These two observations prove the equal-edge assertion.
\end{proof}

\begin{corollary}\label{universal-bases}
For every matroid with $N\ge2$ bases, the centered weight gap satisfies
\[
 d_{\rm TV}\big(\mathcal L(w\Delta_0),\operatorname{Exp}(1)\big)
 \le C/\sqrt{\log N}.
\]
No smaller order holds uniformly, even in Kolmogorov distance for simple connected graphs.
\end{corollary}
\begin{proof}
Two bases differing by more than one exchange cannot span an edge. Indeed at a linear objective exposing both, their total loss vanishes and the exchange matching in Theorem~\ref{bases} gives intermediate optimal bases. Thus all edges have Hamming length two.

For sharpness join $h$ triangles and one cycle of length $m=\lceil e^{h^2}\rceil$ at one common vertex. Trees choose one edge to omit independently in each cycle, giving $N=3^h m$. The width is $w=h w_3+w_m$, where $w_j$ is the expected maximum of $j$ standard normals. Thus $w\asymp h$ by the preceding lower bound and the Gaussian exponential moment upper bound $w_m\le\sqrt{2\log m}$. The tree gap is the minimum of the independent component gaps. For the triangle, using the equivalent centered maximum of three normals $Z$, its log survival at $t$ is
\[
 -t^2/2+\log\E e^{-tZ}
 =-w_3t-(1-\Var Z)t^2/2+O(t^3).
\]
Here $\Var Z<1$ by the strict Gaussian Poincar\'e inequality for a nonaffine function with gradient norm one almost everywhere. Indeed in the orthonormal Hermite expansion the squared gradient integral weights each squared coefficient by its degree, and the variance gives all positive degrees weight one. This identity applies by smoothing the Lipschitz maximum with Gaussian convolution and taking limits. Bound the last cycle's survival by $e^{-w_mt}$. At $t=1/w$ the product is at most $\exp(-1-c h/w^2)$ for large $h$. The deficit is of order at least $1/\sqrt{\log N}$.
\end{proof}

\end{document}